\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\fi
\usepackage[margin=1.1in]{geometry}
\usepackage{amssymb,mathtools,microtype}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Erd\H{o}s Problem 943 and the Asymptotics of Square-Full Triples},
  pdfauthor={Roy van Rijn}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\rad}{rad}
\newcommand{\eps}{\varepsilon}
\newcommand{\ba}{\mathbf a}
\newcommand{\bx}{\mathbf x}
\newcommand{\by}{\mathbf y}
\newcommand{\cB}{c_{\mathrm{BVV}}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}

\title[Erd\H{o}s Problem 943 and the Asymptotics of Square-Full Triples]
  {Erd\H{o}s Problem 943 and the\\ Asymptotics of Square-Full Triples}
\author{Roy van Rijn}
\urladdr{\url{https://orcid.org/0009-0000-2808-0645}}
\subjclass[2020]{11D45, 11N37, 11G50}
\keywords{square-full numbers, additive representations, diagonal conics, truncated Vojta inequality}

\begin{document}
\begin{abstract}
We prove that the number of ordered pairs of positive square-full
integers \(a,b\le X\) with \(a+b=N\) or \(a-b=N\) is
\(O_\eps(X^\eps)\), uniformly for \(1\le N\le 2X\).
This gives the upper bound in Erd\H{o}s problem~943.
The proof uses OpenAI's joint radical theorem on products of marked
lines. A Lean formalization verifies the pointwise bound and the
resulting estimate for triples with a large cube factor.
For \(a+b=c\le X\), write each entry as \(x^2y^3\) with \(y\)
squarefree. We obtain asymptotics with error \(O_\eps(X^{3/7+\eps})\)
both for primitive entries and for primitive roots \(x\).
The first count has the conic constant of Browning and Van Valckenborgh.
Without a coprimality condition the count is
\((C/2)\sqrt X\log X+D\sqrt X+O_\eps(X^{7/16+\eps})\).
The logarithm of the common divisor, divided by \(\log X\), has a
uniform limit on \([0,1]\).
\end{abstract}
\maketitle

\section{Two counting problems}

A positive integer is \emph{square-full} if every prime dividing it
occurs to exponent at least two. We include \(1\).
How many ways can a given integer be written as a sum of two
square-full numbers? How often is the sum itself square-full?
The link between these questions is that fixing any entry in
\(a_1+a_2=a_3\) leaves either a sum or a difference with a prescribed
value. We will need the same estimate for both signs, uniformly in
that value.

Let \(R_\pm(N;X)\) count ordered pairs of positive square-full integers
\(a,b\le X\) with \(a\pm b=N\).

\begin{theorem}\label{thm:pairs}
For every \(\eps>0\), uniformly for \(X\ge2\) and integers
\(1\le N\le 2X\),
\[
                 R_+(N;X)+R_-(N;X)\ll_\eps X^\eps .
\]
Using only the joint radical estimate~\eqref{eq:product}
in a fixed dimension \(m\ge2\) gives
\[
 R_+(N;X)+R_-(N;X)\ll_{m,\eps} X^\eps\rad(N)^{2/m},
 \qquad \rad(N)=\prod_{p\mid N}p.
\]
\end{theorem}

Taking \(X=N\) for \(N\ge2\) gives the upper bound in Erd\H{o}s
problem~943 \cite{Erdos}. The count can vanish. Blomer and Sch\"obel
\cite[Corollary~2]{BS} give \(O_\eps(N^{2/5+\eps})\) for the sum.
Haytoumi \cite{Haytoumi} gives a Lean proof of the bound
\(O_\eps(N^{7/18+\eps})\) for the convolution allowing zero.
For differences, Chan \cite[Theorem~6]{Chan} deduced a bound
\(O_{\eps,N}(X^\eps)\) from \(abc\) for each fixed shift \(N\).
The height restriction is essential even for \(N=1\). The powers
\(x+z\sqrt8=(3+\sqrt8)^j\), \(j\ge1\), give infinitely many pairs
\((x^2,8z^2)\) of difference one.

Let \(A(X)\) count all ordered triples of positive square-full numbers
\[
                        a_1+a_2=a_3\le X .
\]
Write \(P(X)\) for the count with \(\gcd(a_1,a_2,a_3)=1\).
Every square-full number has a unique expression \(x^2y^3\)
with \(x,y>0\) and \(y\) squarefree. Indeed, each prime of odd valuation
contributes one cube and the remaining exponents are even.
We write \(a_i=x_i^2y_i^3\) and let \(Q(X)\) count the triples with
\(\gcd(x_1,x_2,x_3)=1\). These conditions differ even for
\(8+8=16\), where \(\bx=(1,1,4)\) and \(\by=(2,2,1)\).
It contributes to \(Q\) and fails the condition for \(P\).

Put \(R=\max_i y_i\). For \(F=P,Q,A\) write \(F_{\le V}(X)\)
and \(F_{>V}(X)\) for the counts with \(R\le V\) and \(R>V\),
respectively. The full triple asymptotics need only the following
bound for the count with primitive roots.

\smallskip\noindent\textbf{Tail hypothesis \(\mathrm T(v,\sigma)\).}
For fixed \(0<v<1/6\) and \(\sigma>0\), suppose that for every
\(\eps>0\)
\[
                     Q_{>X^v}(X)\ll_\eps X^{1/2-\sigma+\eps}.
\]
Theorem~\ref{thm:pairs} gives \(\mathrm T(1/7,1/14)\) by fixing
one entry (Corollary~\ref{cor:tail}).

\begin{theorem}\label{thm:triples}
For every \(\eps>0\), as \(X\to\infty\),
\[
 \begin{aligned}
 P(X)&=\cB\sqrt X+O_\eps(X^{3/7+\eps}),\\
 Q(X)&=C\sqrt X+O_\eps(X^{3/7+\eps}),\\
 A(X)&=\tfrac12 C\sqrt X\log X+D\sqrt X
                         +O_\eps(X^{7/16+\eps}).
 \end{aligned}
\]
The positive constants \(\cB\) and \(C\) are the convergent series
in~\eqref{eq:series}. The first is the conic series of Browning and
Van Valckenborgh \cite[(2--2)]{BVV}. The real constant \(D\) is
given by~\eqref{eq:second}.
For a uniformly chosen triple in \(A(X)\), uniformly in \(0\le t\le1\)
and in all sets \(S\) of cube-factor vectors,
\[
 \Pr\!\left(\frac{\log\gcd(\ba)}{\log X}\le t,\ \by\in S\right)
   =\frac{t}{C}\sum_{\by\in S}q_{\by}+O(1/\log X),
\]
where \(q_{\by}\) is the summand of \(C\) in~\eqref{eq:series}.
Thus the normalized logarithm has a uniform limit on \([0,1]\)
independent of the limiting cube factors.
\end{theorem}

The formula for \(P\) gives \cite[Conjecture~1.1]{BVV} with the
constant defined by the series. More generally, the proof uses only
\(\mathrm T(v,\sigma)\) to pass from the truncated counts below to the
full counts. With that input the two error exponents \(3/7,7/16\)
become \(1/2-\delta,1/2-\kappa\), respectively, where
\[
  \delta=\min\{1/14,\,1/2-3v,\,\sigma\},\qquad
  \kappa=\frac{\delta}{1+2\delta}.
\]
Thus \(v=1/7,\ \sigma=1/14\) give \(\delta=1/14,\ \kappa=1/16\).
Using just four factors in~\eqref{eq:product} gives
\(\delta=1/22,\ \kappa=1/24\) by Theorem~\ref{thm:four}.

The following result uses no joint radical estimate.

\begin{theorem}[Truncated counts]\label{thm:truncated}
For fixed \(0<v<1/6\) put \(\beta=\min\{v/2,1/2-3v\}\).
For every \(\eps>0\),
\[
 \begin{aligned}
 P_{\le X^v}(X)&=\cB\sqrt X+O_\eps(X^{1/2-\beta+\eps}),\\
 Q_{\le X^v}(X)&=C\sqrt X+O_\eps(X^{1/2-\beta+\eps}).
 \end{aligned}
\]
The maximum \(\beta=1/14\) occurs at \(v=1/7\). As \(X\to\infty\),
\[
 Q(X)\ge (C-o(1))\sqrt X,\qquad
 A(X)\ge (C/2-o(1))\sqrt X\log X.
\]
\end{theorem}

For \(P\), Browning and Van Valckenborgh
\cite[Theorems~1.2 and~1.3]{BVV} stated the lower bound with constant
\(\cB\) and an upper bound \(O_\eps(X^{3/5+\eps})\). Heath-Brown
\cite[Theorem~1.1]{HB} obtained
\(A(X)\ll_\eps X^{3/5-3/1555+\eps}\), allowing arbitrary common
divisor. The distinction between the conic series and another
leading constant proposed for Campana points is discussed by
Shute \cite[Theorem~1.2 and \S4]{Shute}. We use the positive,
ordered convention of \cite{BVV}. We do not determine whether
\(D\) vanishes.

\subsection*{Proof strategy}
Fix \(N\) and remove the common divisor of the summands. Outside
the primes of \(N\), any prime in either reduced entry must still
occur at least twice. Thus a large squarefree part reduces the
product of the remaining radicals. On a product of marked lines
the heights add while each prime of \(N\) counts only once.
OpenAI's joint radical bound \cite{OAILean} then forces a Cartesian
power of the corresponding fractions into one proper algebraic set.
Interpolation bounds their number. For small squarefree parts we
group the slopes by divisors of the reduced target.

For triples, fixing \(\by\) leaves a conic. We sum the uniform
error over small least common multiples of the \(y_i\) and use a
box estimate for the rest. Its additive constant per conic limits
the range of this argument. Beyond the cutoff Theorem~\ref{thm:pairs}
bounds the number of completions of each large-cube entry.
The alternative four-factor argument counts the least square-full
multiple of each reduced triple. Finally the common factor of the
three roots contributes a harmonic sum, explaining both the logarithm
in \(A\) and the uniform law. Section~5.1 also proves the lower bound
of \cite[Theorem~1.2]{BVV} independently of the inversion on p.~209
of that article.

\subsection*{Formal statements}
The Lean supplement proves Theorem~\ref{thm:pairs} for real \(X\)
and the large-cube bound of Corollary~\ref{cor:tail} with \(\theta=0\).
The formulation in Google DeepMind's \emph{Formal Conjectures}
\cite{FormalConjectures} includes zero among the powerful numbers.
For \(N>0\) its ordered convolution is exactly
\[
 r(N)=R_+(N;N)+2\,\mathbf 1_{\{N\ {\rm square\text{-}full}\}}.
\]
The two additional pairs, when present, are \((0,N)\) and \((N,0)\).
For \(N>1\), put \(o(N)=\log(1+r(N))/\log N\). Applying
Theorem~\ref{thm:pairs} with \(\eps/2\) gives \(1+r(N)\le N^\eps\)
eventually for every \(\eps>0\). Thus \(o(N)\to0\) and
\(r(N)\le N^{o(N)}\), as required by the formal statement.

\section{Primitive triples with a common radical divisor}\label{sec:grid}

For a positive primitive triple
\(q=(u,v,w)\) with \(u+v=w\), put \(L(q)=\rad(uvw)\).
Here primitivity means \(\gcd(u,v,w)=1\), equivalently pairwise
coprimality by the equation.

\smallskip\noindent\textbf{Joint radical bound \(\mathrm V_m\) \cite{OAILean}.}
Let \(m\ge1\). For each rational \(0<\rho<1\) there are a proper
closed subset \(Z\subset W=(\PP^1_\Q)^m\) and a constant \(K\)
such that for all positive primitive triples \(q_j=(u_j,v_j,w_j)\)
as above with \(([u_j:w_j])_{j=1}^m\notin Z\),
\begin{equation}\label{eq:product}
 (1-\rho)\sum_{j=1}^m\log w_j
       \le \log\rad\!\left(\prod_{j=1}^m u_jv_jw_j\right)+K .
\end{equation}
The exceptional set and constant depend only on \(m,\rho\).

To deduce this from \texttt{jointRadicalBound} in \cite{OAILean},
take the index set \(\{1,\ldots,m\}\), tolerance \(\rho\), field
parameter \(1\), ground field \(\Q\) and coordinates \(z_j=u_j/w_j\).
The theorem supplies a nonzero polynomial over \(\Q\) before the
points are chosen. Take for \(Z\) the closure of its zero locus on
the affine chart together with the divisors at infinity.
The field cost is constant on \(\Q\). The logarithmic height of
\(z_j\) is \(\log w_j\), since the fraction is reduced and
\(0<u_j<w_j\). The joint radical has zero archimedean contribution.
At \(p\) it contributes \(\log p\) if any \(z_j\) or \(1-z_j\)
is not a \(p\)-adic unit, and zero otherwise. Since
\(1-z_j=v_j/w_j\), these are exactly the primes on the right of
\eqref{eq:product}. This proves the displayed estimate.

The same estimate is the positive rational case of Vojta's truncated conjecture
\cite[Conjectures~2.1 and~2.3, (2.3.1)]{VojtaOriginal}. In his
notation take \(k=\Q\), \(S=\{\infty\}\), \(r=1\),
\(\varepsilon=\rho\) and \(X=W\).
Take the reduced union \(D\) of the inverse images of \(0,1,\infty\)
under the coordinate projections. It has simple normal crossings
and \(\mathcal O(K_W+D)\simeq\mathcal O(1,\ldots,1)\), since each
factor contributes degree \(-2+3=1\). Use this ample bundle also
for the error term. The Segre height is the sum of the coordinate
heights \(\log w_j\), and rational points have zero logarithmic
discriminant. On the product model over \(\Z\), excluding only
the infinite place, reduction meets the three sections in coordinate
\(j\) exactly at primes dividing \(u_j,v_j,w_j\), respectively.
Vojta's definition \cite[\S1, p.~4]{VojtaOriginal} truncates the
multiplicity of the pullback of the whole divisor to one. Thus
each such prime contributes one \(\log p\) across all factors,
even at a crossing. This gives the radical in~\eqref{eq:product}.

For the broader geometric statement see OpenAI
\cite[\S1.1, Theorem~A]{Vojta}. The only height estimate we use
is the joint radical bound just specialized.

The common primes can be shared equally between the \(m\)
coordinates. Keeping this share in the bound lets us count triples
of different heights together.

\begin{lemma}\label{lem:grid}
Fix \(m\ge1\) and \(0<\delta<1\). Uniformly in the
squarefree integer \(D\ge1\), there are \(O_{m,\delta}(1)\) positive
primitive triples \(q=(u,v,w)\), \(u+v=w\), satisfying
\[
           D\mid L(q),\qquad D^{1/m}\frac{L(q)}D\le w^{1-\delta}.
\]
\end{lemma}

\begin{proof}
Choose a rational \(0<\rho<\delta\) and fix \(Z,K\) from
\(\mathrm V_m\) before choosing \(D\). For any \(m\) triples in the
family, repetitions allowed, put \(S=\sum_j\log w_j\). Then
\[
 \log\rad\!\left(\prod_j u_jv_jw_j\right)
 \le \log D+\sum_j\log\frac{L(q_j)}D
 =\sum_j\log\left(D^{1/m}\frac{L(q_j)}D\right)
 \le(1-\delta)S .
\]
Outside \(Z\), equation~\eqref{eq:product} forces
\((\delta-\rho)S\le K\). Remove all triples with
\(\log w\le\max(0,K)/(\delta-\rho)\). Their number is bounded
independently of \(D\). For the remaining reduced fractions
\(E=\{u/w\}\) we have \(E^m\subset Z\).

Choose a nonzero polynomial \(F\) vanishing on
\(Z\cap\mathbb A^m\) in the dense affine chart.
Put \(d=\max_j\deg_j F\).
If \(|E|>d\), take \(d+1\) elements of \(E\). Interpolation
in the first variable makes each coefficient vanish on the
remaining grid. Repeating gives \(F=0\), a contradiction.
Each reduced fraction determines its triple.

The same argument permits an arbitrary positive integer \(B\)
and positive integers \(c(q)\) such that
\(L(q)\mid Bc(q)\) and \(B^{1/m}c(q)\le w^{1-\delta}\).
Indeed the radical of the product divides \(B\prod_j c(q_j)\):
each prime outside \(B\) occurs in at least one of the \(c(q_j)\).
No divisibility of \(L(q)\) by \(B\) is needed.
\end{proof}

In particular, for fixed \(\eta>0\), \(w\le X\) and \(D\mid L(q)\),
the condition
\[
           D\left(\frac{L(q)}{Dw}\right)^m\le X^{-\eta}
\]
gives \(O_{m,\eta}(1)\) triples uniformly in \(D,X\). Indeed
\(D^{1/m}L(q)/D\le w X^{-\eta/m}\le w^{1-\delta}\) with
\(\delta=\min(\eta/m,1/2)\). The lemma includes bounded \(X\)
and requires no common height interval.

\section{Representations of a prescribed integer}\label{sec:pairs}

\begin{proof}[Proof of Theorem~\ref{thm:pairs}]
Fix \(m\ge2\) and \(0<\eta<1\). Choose the sign and
\(g=\gcd(a,b)\mid N\). Write
\[
 a=gU,\qquad b=gV,\qquad n=N/g,\qquad U\pm V=n .
\]
Then \(U,V,n\) are pairwise coprime. The primitive triple is
\((U,V,n)\) for sums and \((V,n,U)\) for differences. In both cases
its largest entry \(H\) lies in \([2,2X]\).

Write uniquely \(U=Dx^2,\ V=Ez^2\) with \(D,E\) squarefree.
A prime outside \(N\) cannot divide \(g\). If it divides \(U\),
its exponent in \(U\) is at least two by square-fullness of \(a\).
It must therefore divide \(x\), even if it divides \(D\) as well.
Likewise every prime of \(V\) outside \(N\) divides \(z\). Hence
\[
     L=\rad(UVn)\mid\rad(N)xz,\qquad DE(xz)^2=UV\le H^2 .
\]
This covers the primes of \(g\) without placing any square-fullness
condition on the reduced entries.

\smallskip\noindent\emph{Large squarefree parts.}
Put \(J=\rad(N)^{2/m}(2X)^\eta\). If \(DE>J\), then
\[
 \rad(N)^{1/m}xz
 \le H\frac{\rad(N)^{1/m}}{\sqrt{DE}}
 < H(2X)^{-\eta/2}\le H^{1-\eta/2}.
\]
Apply the last part of the proof of Lemma~\ref{lem:grid} with
\(B=\rad(N)\) and \(c(q)=xz\). For each sign and \(g\), this gives
\(O_{m,\eta}(1)\) triples over all heights. Each determines the
ordered pair.

\smallskip\noindent\emph{Small squarefree parts.}
Summing \(J/D\) over \(D\le J\) gives \(O(J\log(2J))\) possible
pairs with \(DE\le J\). Fix one pair and consider
\begin{equation}\label{eq:binary}
           Dx^2\pm Ez^2=n,\qquad \gcd(Dx^2,Ez^2)=1 .
\end{equation}
All four factors \(D,E,x,z\) are coprime to \(n\).
If there is a solution, fix one \((r,s)\). Classify each solution
\((x,z)\) by the divisor \(d=\gcd(n,xs+rz)\).
Indeed, \((xs)^2\equiv(rz)^2\pmod n\), so \(n/d\mid xs-rz\).
For a second solution \((x',z')\) with the same divisor, both
\((xs-rz)(x's+rz')\) and \((x's-rz')(xs+rz)\) are divisible by \(n\).
Subtracting and cancelling \(rs\) gives
\[
                          n\mid 2(xz'-x'z).
\]
This argument includes \(n=1\).

Place \(x^2\) and \(z^2\) in dyadic intervals. For two solutions
in the same two intervals each cross product \(xz',x'z\) is less
than twice the other. For the plus sign both are less than
\(n/\sqrt{DE}\le n\), so twice their absolute difference is less
than \(n\). For the minus sign suppose \(z'\ge z\). Then
\[
 2|xz'-x'z|
   =\frac{2n(z'^2-z^2)}{D(xz'+x'z)}
   \le \frac{n(z'^2-z^2)}{\sqrt{DE}\,zz'}<n,
\]
since \(x\ge\sqrt{E/D}\,z\), likewise for the primed variables,
and \(z'^2<2z^2\). Thus the determinant vanishes in both cases.
Proportional positive solutions with the same nonzero right side
are equal.

There are at most \(\tau(N)\) choices for each of \(g,d\), where
\(\tau\) denotes the divisor function. Since \(x^2,z^2\le X\)
and \(J\le(2X)^2\), the two ranges together give
\[
 R_\pm(N;X)\ll_{m,\eta}
          \tau(N)^2\rad(N)^{2/m}X^\eta\log^3(2X).
\]
Take \(0<\eta<\min(1,\eps)\) and apply the divisor bound.
Finally choose \(m>4/\eps\), \(m\ge2\), and use the fixed-dimensional
bound with \(\eps/2\) and \(\rad(N)\le2X\).
\end{proof}

\begin{corollary}\label{cor:tail}
For all \(T\ge1\) we have
\(A_{>T}(X)\ll_\eps X^{1/2+\eps}T^{-1/2}\).
More generally, if \(R_+(N;X)+R_-(N;X)\ll_\eps X^{\theta+\eps}\) uniformly for
\(1\le N\le X\), then for every \(T\ge1\),
\[
                  A_{>T}(X)\ll_\eps X^{1/2+\theta+\eps}T^{-1/2}.
\]
For \(0\le\theta<1/12\) we obtain \(\mathrm T(v,\sigma)\) with
\[
                v=\frac{1+2\theta}{7},\qquad
                \sigma=\frac{1-12\theta}{14}.
\]
\end{corollary}

\begin{proof}
Fix an entry \(N=x^2y^3\le X\) with squarefree \(y>T\).
There are at most \(\sqrt X\sum_{y>T}y^{-3/2}\ll\sqrt{X/T}\)
such targets. The three positions give
\[
 Q_{>T}(X)\le A_{>T}(X)
 \le\sum_N \bigl(R_+(N;X)+2R_-(N;X)\bigr),
\]
so the corresponding average alone suffices. The pointwise
bound gives the general estimate, and Theorem~\ref{thm:pairs}
allows \(\theta=0\). Equating the resulting saving
\(v/2-\theta\) at \(T=X^v\) with \(1/2-3v\) gives the stated \(v,\sigma\).
For these targets \(\rad(N)\le xy\le\sqrt{X/T}\), so
Theorem~\ref{thm:pairs} also gives
\(A_{>T}(X)\ll_{m,\eps}X^\eps(X/T)^{1/2+1/m}\).
\end{proof}

\section{Unconditional estimates for the conics}\label{sec:conics}

For a triple \(\by\) of positive squarefree integers, let
\(P_{\by}(X)\) and \(Q_{\by}(X)\) denote the corresponding
contributions to \(P(X)\) and \(Q(X)\). Both count positive primitive
integral vectors on the smooth conic
\begin{equation}\label{eq:conic}
        \mathcal C_{\by}\colon\quad
         y_1^3x_1^2+y_2^3x_2^2=y_3^3x_3^2
\end{equation}
with \(H_{\by}(\bx)=\max_i(y_i^3x_i^2)^{1/2}\le\sqrt X\).
For \(P_{\by}\) impose in addition
\begin{equation}\label{eq:local}
              \gcd(x_1y_1,x_2y_2,x_3y_3)=1 .
\end{equation}
This is equivalent to primitivity of \(\ba\), which by the sum
equation implies pairwise coprimality of the \(a_i\). In particular
\(P_{\by}=0\) unless \(y_1y_2y_3\) is squarefree.

\subsection{Fixed conics}
We define
\[
 p_{\by}=\lim_{X\to\infty}\frac{P_{\by}(X)}{\sqrt X},
 \qquad
 q_{\by}=\lim_{X\to\infty}\frac{Q_{\by}(X)}{\sqrt X}.
\]
We calculate both limits directly by parametrization. The calculation
also fixes the normalization of the local factors before we estimate
the errors uniformly in Section~\ref{sec:power}.

If the conic has no rational point, the counts vanish and its
adelic space is empty by the Hasse--Minkowski theorem.
Otherwise choose an isomorphism \(\PP^1\to\mathcal C_{\by}\)
over \(\Q\), given by integral binary quadratics \(F_i(r,s)\)
without a common projective zero. Put
\[
 M_\infty(r,s)=\max_i y_i^{3/2}|F_i(r,s)|,\qquad
 M_p(r,s)=\max_i |F_i(r,s)|_p .
\]
For a coprime integral pair \((r,s)\) the positive gcd \(d\) of
the three values divides a fixed integer \(L\ge1\). Indeed,
dehomogenizing in each chart and using B\'ezout in one variable
gives, after homogenizing and clearing denominators, both \(Lr^e\)
and \(Ls^e\) in the ideal of the \(F_i\) for some \(e\).

For a pair in \(U_p=\Z_p^2\setminus p\Z_p^2\) put
\(e_p=\min_i v_p(F_i)\), so \(M_p=p^{-e_p}\).
For \(Q_{\by}\) set \(f_p=1\). For \(P_{\by}\) let \(f_p\) be
the indicator of
\[
                    \min_i v_p(y_i F_i)=e_p .
\]
This imposes~\eqref{eq:local} \emph{after} dividing by the content
of the three values. Since \(e_p\le v_p(L)\) on \(U_p\), both
\(M_p\) and \(f_p\) are determined by finitely many residue classes.
They are identically one there for \(p\nmid Ly_1y_2y_3\).

Define
\[
 I_\infty=\operatorname{area}\{(r,s)\in\mathbb R^2:M_\infty(r,s)\le1\},
 \qquad
 I_p=\int_{U_p}\frac{f_p(r,s)}{M_p(r,s)}\,dr\,ds ,
\]
using Haar measure with \(\Z_p\) of volume one.
For either choice of \(f_p\) the corresponding limit is
\begin{equation}\label{eq:density}
               \frac18 I_\infty\prod_p I_p .
\end{equation}
To see this, first count projective points of all signs. For
coprime parameters the height bound is \(M_\infty\le d\sqrt X\).
The region has area \(d\sqrt X\, I_\infty\) by homogeneity. It is
bounded since \(\max_i |F_i|\) has positive minimum on the real unit
circle, and its boundary has area zero. Partition at the finitely
many primes of \(Ly_1y_2y_3\) into primitive residue classes fixing
\(e_p,f_p\). Lattice counting gives the area times the density of
each class, and the factor \(d=\prod_p p^{e_p}\) weights these
densities by \(1/M_p\) locally. At every remaining prime coprimality
contributes \(1-p^{-2}=I_p\). Indeed, one can first impose the tests
at finitely many primes. In a box of radius \(R\ll_{\by} X^{1/4}\)
the number of nonzero vectors divisible by some prime above \(D\)
is at most \(\sum_{D<p\le R} O((R/p)^2)\ll R^2/D\).
This justifies passage to the product.

Each projective parameter occurs twice, from opposite coprime
pairs. Away from the finitely many projective points on the axes,
each positive triple of roots has four sign patterns modulo
simultaneous sign. All have the same height and pass the same
local tests. These two divisions give~\eqref{eq:density}, with
no division for interchanging the summands.

\subsection{Normalization of the constants}
We define the two leading constants by
\begin{equation}\label{eq:series}
       \cB=\sum_{\by}p_{\by}, \qquad C=\sum_{\by}q_{\by},
\end{equation}
where the sums range over all triples of positive squarefree
integers. Both have a positive term at \((1,1,1)\). Indeed coprime
integers \(r>s>0\) of opposite parity with \(r^2+s^2\le\sqrt X\)
give \(\gg\sqrt X\) distinct primitive Pythagorean triples by the
usual parametrization and lattice count.

We check the normalization of \(p_{\by}\) directly against
\cite[(2--1) to (2--8)]{BVV}. Suppose \(y_1y_2y_3\) is squarefree and
\(\mathcal C_{\by}\) has a rational point.
In the parameter \(u=r/s\), put \(f_\infty=1\) and interpret
\(f_p(u,1)\) by scaling to \(U_p\). The test is invariant under
scaling. The change of variables \((r,s)=(us,s)\) gives
\[
 I_\infty=\int_{\mathbb R}\frac{du}{M_\infty(u,1)},\qquad
 I_p=(1-p^{-1})\int_{\Q_p}\frac{f_p(u,1)}{M_p(u,1)}\,du .
\]
At the real place integrate \(|s|\) over
\(|s|\le M_\infty(u,1)^{-1/2}\). At \(p\) the condition
\(|s|_p\max(1,|u|_p)=1\) picks a single shell, of integral
\(1-p^{-1}\) against \(ds/|s|_p\).

These integrals use exactly the local anticanonical measures.
Indeed the conic embedding pulls the anticanonical bundle back to
\(\mathcal O_{\PP^1}(2)\). In the chart \(s=1\) the frame \(s^2\)
has norm \(1/M_v(u,1)\) for the height defined above.
Identifying this frame with \(\partial/\partial u\) gives the
local measure \(du/M_v(u,1)\), up to a common rational scalar
whose absolute values cancel by the product formula. For \(p\nmid 2y_1y_2y_3\)
the inverse convergence factor of \cite[(2--5), (2--6)]{BVV} is
\(1-p^{-1}\). At the excluded primes it is one, but the residue
in \cite[(2--7)]{BVV} is precisely \(\prod_{p\mid 2y_1y_2y_3}(1-p^{-1})\).
Thus every finite prime supplies the factor in \(I_p\) exactly once.
The volume factor of
\cite[(2--4)]{BVV} is \(1/2\), the same factor as for opposite
parameter pairs. Consequently
\[
 p_{\by}=\tfrac14 c_{H_{\by}}
          \bigl(\mathcal C_{\by}(\mathbb A_{\Q})^+\bigr),
\]
where the superscript \(+\) imposes~\eqref{eq:local} on locally
primitive coordinates. This proves the identification with
\cite[(2--2)]{BVV} term by term.

\subsection{A uniform bound when primes are shared}
The box estimate of Browning and Van Valckenborgh
\cite[arXiv version, Lemma~3, \(d=2\)]{BVV} requires pairwise
coprime coefficients and only \(\gcd(u_1,u_2,u_3)=1\) for the variables.
The count \(Q_{\by}\) allows every pattern of
overlap among the \(y_i\). We remove the shared primes before
applying that estimate.

Let \(h_0\) be the product of primes dividing all three \(y_i\),
let \(h_i\) be the product of those dividing exactly the two
components other than \(i\), and let \(b_i\) be the product of
those dividing \(y_i\) alone. These seven integers are pairwise
coprime, and
\[
           h=h_0h_1h_2h_3,\qquad y_i=(h/h_i)b_i .
\]
For \(p\mid h_i\), the other two terms of~\eqref{eq:conic} are
divisible by \(p^3\). Thus \(p^3\mid x_i^2\), so \(p^2\mid x_i\).
Write \(x_i=h_i^2 u_i\) and divide by \(h^3\). This gives
\[
       D_1u_1^2+D_2u_2^2=D_3u_3^2,\qquad D_i=h_i b_i^3,
       \qquad 0<u_i\le Z_i=\sqrt{\frac{X}{h^3 D_i}} .
\]
Now the \(D_i\) are pairwise coprime and a common divisor of the
\(u_i\) divides all \(x_i\). Retain only primitivity of the \(u_i\).
If any \(Z_i<1\) the count is zero. Otherwise the cited estimate
with \(D_0=D_1D_2D_3\) gives
\begin{equation}\label{eq:box}
 \begin{aligned}
 P_{\by}(X)\le Q_{\by}(X)
 &\ll 2^{\omega(D_0)}
       \left(1+\left(\frac{Z_1Z_2Z_3}{D_0}\right)^{1/3}\right)\\
 &=2^{\omega(D_0)}+\sqrt X\,w(\by),\qquad
 w(\by)=\frac{2^{\omega(D_0)}}{h^{3/2}\sqrt{D_0}}.
 \end{aligned}
\end{equation}
The journal version \cite[Lemma~4.1]{BVV} gives \(D_0^\rho\)
in place of \(2^{\omega(D_0)}\) for any \(\rho>0\). This also
suffices for our asymptotics. Since \(D_0\le\ell^3\) for
\(\ell=\operatorname{lcm}(y_1,y_2,y_3)\), we may take
\(3\rho<1/2-\alpha\) for the moment of order \(\alpha\)
in Section~5.2 and \(9\rho<\eps\) for the additive errors.

The weight \(w\) is summable. Its denominator is
\(h_0^{3/2}(h_1h_2h_3)^2(b_1b_2b_3)^{3/2}\), and bounding
\(2^{\omega(D_0)}\ll_\eps D_0^\eps\) with \(0<\eps<1/6\) leaves
seven exponents greater than one. In particular
\(0\le p_{\by}\le q_{\by}\ll w(\by)\), proving convergence
in~\eqref{eq:series}.

\section{A power saving in the conic sum}\label{sec:power}

For a triple \(\mathbf d\) of positive integers, let \(F_{\mathbf d}(U)\)
count positive primitive integral vectors \(\mathbf z\) satisfying
\(d_1z_1^2+d_2z_2^2=d_3z_3^2\le U\).
Sofos \cite[Theorem~1.1]{Sofos} gives a uniform conic estimate
with polynomial dependence on the coefficients. For primitive
isotropic ternary forms, Heath-Brown \cite[Theorem~1]{HBConics}
partitions primitive zeros among lattices in three variables.
Here the diagonal height allows us to reduce a binary quadratic
form on each lattice of \emph{parameters}. Appendix~\ref{sec:appendix}
gives the argument, allowing common coefficient factors.

\begin{lemma}[Unconditional]\label{lem:uniform}
For \(\Delta=4d_1d_2d_3\) there is a constant \(f_{\mathbf d}\ge0\)
such that for every \(\eps>0\), uniformly in \(\mathbf d\) and \(U>0\),
\[
 F_{\mathbf d}(U)=f_{\mathbf d}\sqrt U+
             O_\eps\bigl(\Delta^\eps U^{1/4}\log(2+U)\bigr).
\]
\end{lemma}

\subsection{An unconditional inversion}
Write \(W=y_1y_2y_3\) and
\(\ell=\operatorname{lcm}(y_1,y_2,y_3)\).
For \(Q_{\by}(X)\) we simply use \(F_{(y_i^3)}(X)\).
For \(P_{\by}\) assume \(W\) is squarefree. At a prime
\(p\mid y_i\), condition~\eqref{eq:local} excludes precisely the
event that both other roots are divisible by \(p\). First impose
primitivity only outside \(W\). In inclusion--exclusion, select
the events at the primes of \(k_i\mid y_i\), set \(k=k_1k_2k_3\)
and write \(x_i=(k/k_i)v_i\). Dividing by \(k^2\) changes the
coefficients to \(y_i^3/k_i^2\).

The common divisor \(l=\gcd(v_1,v_2,v_3)\) may be any integer
supported on \(W\), since the multipliers \(k/k_i\) are units
outside \(W\). Conversely, multiplying a primitive solution by
such an \(l\) gives precisely the allowed vectors for the selected
events, with any further events permitted. This gives the exact
identity, valid for every \(X\ge1\),
\begin{equation}\label{eq:inversion}
 P_{\by}(X)=\sum_{k_i\mid y_i}\mu(k)
        \sum_{l\mid W^\infty}
        F_{(y_i^3/k_i^2)}\!\left(\frac{X}{(kl)^2}\right),
\end{equation}
where \(l\mid W^\infty\) means that every prime of \(l\)
divides \(W\), and includes \(l=1\).

The M\"obius inversion for \(N^+_{\mathcal C_{\by},H_{\by}}\)
in \cite[\S3, p.~209, right column]{BVV}, just before the
application of (3--1), uses projective counts on the transformed
conics. Their height is evaluated on primitive coordinates
\cite[p.~206]{BVV}. Restricting to nonzero coordinates and
dividing by four for signs therefore gives
\[
 J_{\by}(X)=\sum_{k_i\mid y_i}\mu(k)F_{(y_i^3/k_i^2)}(X/k^2).
\]
This retains only \(l=1\) in~\eqref{eq:inversion}. Each primitive
projective representative must instead be counted once for every
allowed multiple \(l\) within the height bound.
For example, take \(\by=(1,1,5)\) and \(X=3125\).
Neither conic has a rational point on an axis, since
\(125\) and \(5\) are nonsquares.
The \(l=5\) terms contribute
\[
           F_{(1,1,125)}(125)-F_{(1,1,5)}(5)=4-2=2 .
\]
Indeed the third root is one in both counts. The first two roots
are \((2,11),(5,10)\) and their reversals in the first count,
and \((1,2),(2,1)\) in the second. Higher powers of \(5\)
contribute nothing. Hence \(P_{\by}(3125)-J_{\by}(3125)=2\).
For instance, the negative term with \(k=5\) counts \((2,11,5)\)
on \(v_1^2+v_2^2=5v_3^2\), yet its inverse image
\((10,55,5)\) has common divisor five. The positive term with
\(l=5\) restores the cancellation.

The discrepancy affects the leading term on a fixed conic.
Indeed~\eqref{eq:inversion} gives
\(P_{\by}(X)=\sum_{l\mid W^\infty}J_{\by}(X/l^2)\).
Inverting on these primes and taking the fixed-conic limit yields
\[
 J_{\by}(X)=\sum_{s\mid W}\mu(s)P_{\by}(X/s^2),\qquad
 \lim_{X\to\infty}\frac{J_{\by}(X)}{\sqrt X}
       =p_{\by}\prod_{p\mid W}(1-p^{-1}).
\]
Thus the displayed per-conic step fails when \(W>1\) and
\(p_{\by}>0\). The lower bound of \cite[Theorem~1.2]{BVV}
nevertheless holds with the series \cite[(2--2)]{BVV}. For every
fixed \(T\), positivity and Section~4.2 give
\(\liminf_{X\to\infty}P(X)/\sqrt X\ge\sum_{R\le T}p_{\by}\).
Let \(T\to\infty\). This argument needs neither the disputed
inversion nor an estimate uniform in \(\by\).

Applying Lemma~\ref{lem:uniform} to~\eqref{eq:inversion}, the main
terms converge absolutely and the errors cost at most a factor
\[
        \tau(W)\prod_{p\mid W}(1-p^{-1/2})^{-1}\ll_\eps W^\eps
\]
beyond the individual error at \(X\), with \(\Delta\le4W^3\).
Treat the finitely many small primes separately and apply both
bounds with a smaller exponent allowance. Taking \(X\to\infty\)
for fixed \(\by\) identifies the leading coefficient with
\(p_{\by}\). For all vectors, including those with \(P_{\by}=0\),
we obtain
\begin{equation}\label{eq:single}
 |P_{\by}(X)-p_{\by}\sqrt X|+|Q_{\by}(X)-q_{\by}\sqrt X|
       \ll_\eps X^{1/4}\log(2X)W^\eps .
\end{equation}

\subsection{Summing the errors up to the cutoff}
The useful cutoff is the least common multiple \(\ell\).
Each prime of \(\ell\) selects one of seven nonempty subsets
of the coordinates, so there are \(7^{\omega(\ell)}\) vectors
for each squarefree \(\ell\). Moreover
\(\ell=hb_1b_2b_3\), and hence
\[
             \sum_{\by} w(\by)\ell^\alpha<\infty
                    \qquad(0<\alpha<1/2).
\]
Indeed \(D_0\le\ell^3\) in~\eqref{eq:box}, and \(w(\by)\ll_\eps
\ell^{-3/2+\eps}\). The product \(W\) would charge some primes
three times.

Fix \(0<v<1/6\), \(V=X^v\) and \(\beta=\min\{v/2,1/2-3v\}\).
Let \(E_{\by}(X)\) denote the left side of~\eqref{eq:single}.
For \(\ell\le V\) we have \(R\le\ell\) and \(W\le\ell^3\), so
summing~\eqref{eq:single} costs \(O_\eps(X^{1/4+\eps}V)\).
For \(\ell>V\) the moment bounds all main terms and the volume
terms of~\eqref{eq:box} by \(O_\eps(\sqrt X\,V^{-1/2+\eps})\)
in total. This includes the main terms for \(R>V\).
On \(R\le V\) the additive terms cost \(O_\eps(V^{3+\eps})\).
Since \(X^{1/4}V\le\sqrt X\,V^{-1/2}\) for \(v\le1/6\),
we have proved unconditionally that
\[
  \sum_{R\le V} E_{\by}(X)
       +\sqrt X\sum_{R>V}(p_{\by}+q_{\by})
          \ll_\eps X^{1/2-\beta+\eps}.
\]
By the triangle inequality this proves the two truncated asymptotics of
Theorem~\ref{thm:truncated}. In particular
\(Q(X)\ge Q_{\le X^{1/7}}(X)\ge(C-o(1))\sqrt X\).
We prove the lower bound for \(A\) in Section~\ref{sec:common}.

\subsection{Removing the cutoff}\label{sec:remove}
Use \(\mathrm T(1/7,1/14)\) from Corollary~\ref{cor:tail}, or more
generally any \(\mathrm T(v,\sigma)\). Replace \(v\) by \(\max(v,1/7)\)
and put \(V=X^v\). This only shrinks the tail and leaves
\(\delta\) defined after Theorem~\ref{thm:triples} unchanged.
The only omitted counts satisfy
\[
 \sum_{R>V}\bigl(P_{\by}(X)+Q_{\by}(X)\bigr)
   \le 2Q_{>V}(X)\ll_\eps X^{1/2-\sigma+\eps}.
\]
Adding this to the unconditional estimate yields, with
\(\delta=\min\{\beta,\sigma\}\),
\begin{equation}\label{eq:absolute}
 \sum_{\by}\left(|P_{\by}(X)-p_{\by}\sqrt X|
           +|Q_{\by}(X)-q_{\by}\sqrt X|\right)
           \ll_\eps X^{1/2-\delta+\eps}.
\end{equation}
Taking \(\delta=1/14\) proves the first two estimates of
Theorem~\ref{thm:triples}.
In particular the vector \(\by\) in a uniform sample from \(Q(X)\)
has limiting mass \(q_{\by}/C\).

\subsection{Least square-full representatives}\label{sec:direct}
We now prove the tail bound directly in dimension four. We first
count the least square-full multiple of each primitive additive
triple. At this multiple the three cube factors have disjoint
prime supports. This allows us to select a common radical divisor
by the size of the \emph{middle} cube factor. The other multiples
can be restored by an elementary divisor sum.

\begin{lemma}[Unconditional]\label{lem:least}
Let \(q=(u,v,w)\) be a positive primitive triple with \(u+v=w\).
Put
\[
 d=\prod_{p:\,v_p(uvw)=1}p .
\]
The least square-full multiple of \(q\) is \(\ba=d^2q\), of height
\(H=d^2w\). Write \(a_i=x_i^2y_i^3\) and \(W=y_1y_2y_3\).
Then \(W\) is squarefree and \(d\mid W,\ d\mid L(q)\).

All square-full multiples of \(q\) are uniquely of the form
\[
 \ba'=k^2 h_d(e)\ba,\qquad
 h_d(e)=\frac{e^3}{\gcd(e,d)^2}=fb^3,\qquad
 e=fb\ \text{squarefree},\quad f\mid d,\quad (b,d)=1 .
\]
Here \(k\ge1\) is the gcd of the new roots. The new cube factors satisfy
\[
 y'_i=\frac{y_i e}{\gcd(y_i,e)^2},\qquad
 \ell'=\operatorname{lcm}(y'_1,y'_2,y'_3)\mid Wb .
\]
A square-full triple has square gcd precisely when its cube factors
have squarefree product. Among triples with primitive roots these
are exactly the least representatives.
\end{lemma}

\begin{proof}
At every prime at least two entries of \(q\) are units. Thus \(gq\)
is square-full exactly when \(g\) is square-full and \(d^2\mid g\).
This gives the least representative. Multiplication by \(d^2\)
preserves parity of valuations, so a prime occurs in at most one
\(y_i\), and every prime of \(d\) occurs in one.

Let \(e\) be the product of primes of odd valuation in \(g/d^2\).
At such a prime the minimum allowed odd exponent in \(g/d^2\) is
one if \(p\mid d\) and three otherwise. Taking \(f=(e,d)\) and
\(b=e/f\) leaves a unique square \(k^2\). Conversely every such
choice works. Before multiplying by \(k^2\), the two unit entries
of \(q\) acquire exponent three at \(p\mid e\), so their roots
are units. At \(p\nmid e\) these entries retain exponent zero
unless \(p\mid d\). In that case the three exponents are
\(3,2,2\) in some order, again giving a unit root. Thus the root
gcd is exactly \(k\), including at primes shared by \(k\) and \(e\).

Odd valuations in the multiplier toggle membership in each cube
factor, giving the formula for \(y'_i\). As \(f\mid d\mid W\),
all primes of the squarefree \(\ell'\) divide \(Wb\), even if
\(b\) shares primes with \(W\). If \(e>1\), each prime of \(e\)
now occurs in at least two cube factors. Hence their product is
squarefree exactly when \(e=1\), equivalently when \(g\) is a square
since \(\gcd(q)=1\). Adding \(k=1\) leaves just \(g=d^2\).
\end{proof}

For example, \(q=(1,1,2)\) has \(d=2\). The least representative
is \((4,4,8)\), with \(\by=(1,1,2)\). Taking \(f=2\), \(b=k=1\)
gives the triple \((8,8,16)\) from Section~1, with \(\by'=(2,2,1)\).

\subsection{The tail in dimension four}
Let \(\mathcal L_{>Z}(X)\) count least representatives with
\(H\le X\) and \(W>Z\). Order their cube factors as
\(y_-\le y_0\le y_+\), breaking ties by index. We use two
divisors of \(L=L(q)\). A large median makes the radical of
its entry small. For a small median the product of the other
two cube factors is large enough to give a saving in the grid.

\begin{lemma}\label{lem:leasttail}
For \(X\ge1,\ Z>0\) and \(0<\rho<1/2\), the estimate \(\mathrm V_4\) gives
\[
 \mathcal L_{>Z}(X)\ll_\rho
 X^{5/11+\rho}+\sqrt X\,\max(1,Z)^{-1/2+\rho}.
\]
\end{lemma}

\begin{proof}
For \(Z<W\le X^{5/11+\rho/2}\) use~\eqref{eq:box}. By
Lemma~\ref{lem:least} the roots are primitive and \(\ell=W\).
For each squarefree \(W\) there are \(3^{\omega(W)}\) ordered
factorizations into the \(y_i\), and \(D_0=W^3\). Since \(W\le X\),
the additive cost per product is \(O_\rho(X^{\rho/2})\).
The volume terms give the second bound by the moment of
Section~5.2 with \(\alpha=1/2-\rho\).

Now take \(W>X^{5/11+\rho/2}\). Each prime of \(d\) divides
one entry of \(q\) and all three entries of \(d^2q\). Other primes
of \(L\) divide just one entry of each triple. Thus
\(\prod_i\rad(a_i)=d^2L\), and both \(W\) and the radical \(B_0\)
of the entry with cube factor \(y_0\) divide \(L\). Using
\(\rad(a_i)\le x_i y_i\le\sqrt{H/y_i}\) on all three entries,
then on the two outside the median, gives
\[
 \frac Lw\le\sqrt{\frac H W},\qquad
 B_0\le\sqrt{X/y_0},\qquad
 \frac{L}{B_0w}\le\sqrt{\frac{y_0}W}.
\]
Write \(G_m(B)=B(L/(Bw))^m\). If \(B\mid L\) and
\(G_m(B)\le X^{-c}\) for fixed \(0<c<m\), then \(w\le X\)
allows Lemma~\ref{lem:grid} with \(\delta=c/m\) under \(\mathrm V_m\).

To have at most \(X^{5/11}\) choices for \(B_0\) it suffices that
\(\sqrt{X/y_0}\le X^{5/11}\), or \(y_0\ge X^{1/11}\).
In this case take \(B=B_0\). Since \(y_0^2\le W\),
\[
 G_4(B)\le X^{1/2}y_0^{3/2}W^{-2}
       \le X^{1/2}W^{-5/4}< X^{-3/44}.
\]
If \(y_0<X^{1/11}\), take \(B=W/y_0=y_-y_+\). Then
\[
 X^{4/11+\rho/2}< B\le X^{1/11+1/3}< X^{5/11},\qquad
 G_4(B)\le\frac{X^2}{W^2 B^3}<X^{-5\rho/2}.
\]
Here the extra \(\rho/2\) in the cutoff supplies the strict saving. Indeed,
at \(W=X^s\) and \(y_0=X^{1-2s}\) the last bound would be
\(X^{5-11s}\). In either case there are \(O_\rho(1)\) reduced
triples per \(B\), each giving one least representative.
\end{proof}

\begin{theorem}\label{thm:four}
The four-factor estimate \(\mathrm V_4\) implies \(\mathrm T(1/7,1/22)\).
In particular all conclusions of Theorem~\ref{thm:triples} hold
under \(\mathrm V_4\) with \(\delta=1/22\) and \(\kappa=1/24\).
\end{theorem}

\begin{proof}
Put \(V=X^{1/7}\). In Lemma~\ref{lem:least} take \(k=1\).
If \(\max y'_i>V\), then \(V<\ell'\le Wb\). Also
\(Hfb^3\le X\). For fixed \(b\) and least representative there
are at most \(\tau(d)\ll_\rho X^\rho\) choices of \(f\), since
\(d\le\sqrt X\). Dropping \(f\) from the height bound and allowing
all positive \(b\) gives
\[
 Q_{>V}(X)\ll_\rho X^\rho
   \sum_{b\le X^{1/3}}\mathcal L_{>V/b}(X/b^3).
\]
In Lemma~\ref{lem:leasttail} the first terms sum to
\(O_\rho(X^{5/11+\rho})\) before the outer factor, since
\(\sum b^{-15/11}<\infty\). For \(0<\rho<1/2\) use
\(\max(1,V/b)^{-1/2+\rho}\le(V/b)^{-1/2+\rho}\) even for \(b>V\).
The remaining terms sum to at most
\(\sqrt X\,V^{-1/2+\rho}\sum_b b^{-1-\rho}
 \ll_\rho X^{3/7+\rho/7}\).
Taking \(0<\rho<\min(1/2,\eps/3)\) gives
\(Q_{>V}(X)\ll_\eps X^{5/11+\eps}\), as required.
\end{proof}

\subsection{The limit of the three-factor argument}
The median estimate alone gives \(G_3(B_0)\le X^{1/2}/W\).
Near \(W=X^{1/2}\) we can still discard all triples for which \(L\)
has a divisor in a suitable interval.

\begin{corollary}\label{cor:three}
Assume \(\mathrm V_3\) and fix \(0<\eta<1/200\).
Among least representatives of height at most \(X\), let
\(E_\eta(X)\) count those satisfying all the following conditions.
\[
 \begin{gathered}
 X^{1/2-\eta}<W<X^{1/2+\eta},\qquad y_-\le X^{7\eta},\\
 X^{1/4-3\eta}\le y_0\le y_+\le X^{1/4+4\eta},\\
 L\text{ has no divisor in }[X^{3/8+\eta},X^{1/2-\eta}].
 \end{gathered}
\]
Require also that \(W\) be a product of an integer \(<X^{2\eta}\)
and at most four primes, each \(>X^{1/8-3\eta}\).
If \(E_\eta(X)\ll X^{1/2-\lambda}\) for some \(\lambda>0\), then
\(\mathrm T(1/7,\min\{\eta,\lambda\})\) holds.
\end{corollary}

\begin{proof}
The box bound~\eqref{eq:box} and the moment in Section~5.2 bound the
contribution of \(Z<W\le X^{1/2-\eta}\) by
\[
 O_\rho(X^{1/2-\eta+\rho}+\sqrt X\max(1,Z)^{-1/2+\rho}).
\]
For \(W>X^{1/2-\eta}\) we have \(W\le X^{1/3}y_0^2\), so
\(B_0\le X^{11/24+\eta/4}\le X^{1/2-\eta}\). We have
\[
 G_3(B_0)\le X^{1/2}y_0 W^{-3/2}\le X^{1/2}/W .
\]
This is at most \(X^{-\eta}\) if \(W\ge X^{1/2+\eta}\)
or, by the first bound, if \(y_0<X^{1/4-3\eta}\).
The remaining bounds on \(y_-\) and \(y_+\) follow by division.
For any divisor \(B\) of \(L\) in the displayed interval,
\[
 G_3(B)\le X^{3/2}W^{-3/2}B^{-2}\le X^{-\eta/2}.
\]
Each of these applications of Lemma~\ref{lem:grid} therefore costs
\(O_\eta(X^{1/2-\eta})\) in total.

For the surviving triples, a divisor \(g\mid W\) in
\([X^{2\eta},X^{1/8-3\eta}]\) would put \(W/g\) in the excluded
interval. The product of primes of \(W\) below \(X^{2\eta}\)
is less than \(X^{2\eta}\), since the first partial product reaching
that threshold would be below \(X^{4\eta}\le X^{1/8-3\eta}\).
At most four primes remain since \(5(1/8-3\eta)>1/2+\eta\).
This leaves just \(E_\eta(X)\). Put \(s=1/2-\min\{\eta,\lambda\}\).
The assumed bound thus gives an additive term \(O_\rho(X^{s+\rho})\)
in the least-representative estimate. Restoring the multipliers
of Lemma~\ref{lem:least} as above costs
\(O_\rho(X^{s+2\rho}\sum_b b^{-3s}+X^{3/7+8\rho/7})\).
Since \(s>3/7\), taking \(\rho\) sufficiently small proves the claim.
\end{proof}

With the full pointwise theorem this exceptional count is small.
Indeed \(y_+\ge X^{1/4-3\eta}\), so Corollary~\ref{cor:tail} with
\(T=X^{1/4-3\eta}/2\) gives
\[
 E_\eta(X)\ll_{\eta,\eps} X^{3/8+3\eta/2+\eps}.
\]
The remaining question is whether one can save a power using only
the three-factor estimate. In this range the roots paired with
\(y_0,y_+\) are at most \(X^{1/8+9\eta/2}\).

\section{Restoring the common square}\label{sec:gcd}

\subsection{An unconditional counting identity}\label{sec:common}
Put \(k=\gcd(x_1,x_2,x_3)\). Dividing by \(k^2\) preserves the
\(y_i\) even at primes dividing \(k\), and gives primitive roots.
Multiplying back recovers exactly the triples with root gcd \(k\).
Hence for \(X\ge1\),
\begin{equation}\label{eq:common}
                    A(X)=\sum_{k\le\sqrt X} Q(X/k^2).
\end{equation}

The estimate at \(v=1/7\) gives \(Q(t)\ge C\sqrt t-O(t^{1/2-b})\)
for \(t\ge1\) and fixed \(0<b<1/14\). Thus~\eqref{eq:common}
completes Theorem~\ref{thm:truncated} by giving
\[
 A(X)\ge C\sqrt X\sum_{k\le\sqrt X}\frac1k
      -O\left(X^{1/2-b}\sum_{k\le\sqrt X}k^{-1+2b}\right)
 \ge \tfrac12 C\sqrt X\log X-O(\sqrt X).
\]

For any integer \(1\le K\le\sqrt X\), put \(U=X/K^2\) and
\(q_n=Q(n)-Q(n-1)\) with \(Q(0)=0\).
Counting the terms with \(k>K\) by the height \(n\) after division
gives a second exact identity
\[
 A(X)=\sum_{k\le K}Q(X/k^2)
       +\sum_{n\le U}q_n\left(\left\lfloor\sqrt{X/n}\right\rfloor-K\right).
\]

\subsection{The unrestricted asymptotic}
Under \(\mathrm T(v,\sigma)\), equation~\eqref{eq:absolute} gives
\(E(t)=Q(t)-C\sqrt t\ll_\eps t^{1/2-\delta+\eps}\) for \(t\ge1\).
With Euler's constant \(\gamma\), put
\begin{equation}\label{eq:second}
        D=C\gamma+\frac12\int_1^\infty E(t)t^{-3/2}\,dt .
\end{equation}
The integral converges absolutely by taking \(0<\eps<\delta\).

Take \(K=\lfloor X^\kappa\rfloor\) in the preceding split.
The first sum equals
\[
 C\sqrt X(\log K+\gamma)
 +O_\eps\bigl(\sqrt X/K+X^{1/2-\delta+\eps}K^{2\delta}\bigr)
\]
by summing \(k^{-1+2\delta}\). Removing the floor in the other sum
costs \(O(Q(U))=O(\sqrt X/K)\). Partial summation and
\(\sqrt{X/U}=K\) give
\[
 \sqrt X\sum_{n\le U}\frac{q_n}{\sqrt n}-KQ(U)
      =\frac{\sqrt X}{2}\int_1^U Q(t)t^{-3/2}\,dt .
\]
The logarithms combine by \(\log K+\frac12\log U=\frac12\log X\).
Extending the integral of the error to infinity costs
\(O_\eps(\sqrt X\,U^{-\delta+\eps})\). Since \(U\asymp X^{1-2\kappa}\)
and \(\delta(1-2\kappa)=\kappa\), all errors are
\(O_\eps(X^{1/2-\kappa+\eps})\), proving the expansion
for \(A(X)\).

\subsection{Joint distribution of the gcd and the cube factors}
Put \(g=\gcd(\ba)\). After division by \(k\), at least one root
is a unit at each prime, so
\[
                    k^2\mid g\mid k^2\ell^3 .
\]
For \(S\) any set of cube-factor vectors and \(0<K_{\by}\le\sqrt X\)
consider
\[
 N(S,K)=\sum_{\by\in S}\sum_{k\le K_{\by}}Q_{\by}(X/k^2).
\]
Replacing each \(Q_{\by}(X/k^2)\) by \(q_{\by}\sqrt X/k\)
costs \(O(\sqrt X)\) uniformly in \(S,K\). Indeed, sum first over
\(\by\) at fixed \(k\), use~\eqref{eq:absolute} with a fixed
\(0<\eps<\delta\), and bound the total error by a constant times
\[
 X^{1/2-\delta+\eps}\sum_{k\le\sqrt X}k^{-1+2\delta-2\eps}
 \ll\sqrt X .
\]
The bound extends down to \(X/k^2=1\) by convergence of the series.
Thus
\[
 N(S,K)=\sqrt X\sum_{\by\in S}q_{\by}\log^+ K_{\by}+O(\sqrt X),
 \qquad \log^+ u=\max(0,\log u),
\]
since the harmonic sum is empty for \(u<1\) and otherwise equals
\(\log u+O(1)\).

The count with \(g\le X^t\) and \(\by\in S\) lies between these
sums with cutoffs \(X^{t/2}\ell^{-3/2}\) and \(X^{t/2}\).
For \(0\le t\le1\) their positive logarithms differ by at most
\(\tfrac32\log\ell\). By Section~5.2,
\(\sum_{\by}q_{\by}(1+\log\ell)<\infty\). Both sums therefore equal
\[
       \tfrac12 t\sqrt X\log X\sum_{\by\in S}q_{\by}+O(\sqrt X),
\]
even if \(S\) depends on \(X,t\). Dividing by \(A(X)\) proves
Theorem~\ref{thm:triples}. The uniform error has optimal order,
since at \(t=0\) with all vectors the probability is
\(P(X)/A(X)\sim 2\cB/(C\log X)\).

\paragraph{Distinct ratios.}
Put
\(B=\sum_{W\ {\rm squarefree}}q_{\by}\).
Each distinct ratio \(a_1/a_3=u/w\) in \(A(X)\) determines exactly
one least representative of height at most \(X\). By
Lemma~\ref{lem:least} and~\eqref{eq:absolute} the number of such
ratios is \(B\sqrt X+O_\eps(X^{1/2-\delta+\eps})\).
Taking \(t=1\) and the same set of vectors in the joint law gives
\(B/C+O(1/\log X)\) for the proportion with square gcd.

\section{Numerical comparisons}\label{sec:numbers}

We counted by addition independently of the conic densities.
For each squarefree \(y\le 10^3\) we generated the integers
\(x^2y^3\le10^9\) and stored their roots and cube factors.
For each \(c\) in this list we tried every listed \(a\le c/2\),
tested membership of \(c-a\) and counted both orders unless
\(2a=c\). This exhausts the triples by uniqueness of the decomposition.
Write \(S(X)\) for the count with square gcd. The four columns
in the following comparison have predicted limits
\(\cB,C,C,B/C\), respectively.
\[
\begin{array}{c|rrrr}
 X & P/\sqrt X & Q/\sqrt X & 2A/(\sqrt X\log X) & S/A\\ \hline
 10^5 & 1.7519 & 7.0044 & 3.5257 & 0.6016\\
 10^6 & 1.9100 & 8.6610 & 4.3581 & 0.5682\\
 10^7 & 2.0751 & 10.3116 & 5.2086 & 0.5427\\
 10^8 & 2.1920 & 11.8297 & 6.0342 & 0.5204\\
 10^9 & 2.2808 & 13.1546 & 6.8207 & 0.5023
\end{array}
\]
The last row comes from
\((P,Q,A,S)=(72124,415986,2234891,1122682)\).
The last three values of \(P\) agree with \cite[Table~1]{BVV}.

For comparison, restrict each series to triples whose \emph{least}
representative has \(W\le T\). Appendix~\ref{sec:localnum} gives the
local calculation. Thus \(Q_{30}\) restricts the least product,
whereas \(Q_{\le30}\) restricts the current maximum cube factor.
\[
\begin{array}{c|rrrr}
 T & c_{\mathrm{BVV},T} & B_T & C_T & B_T/C_T\\ \hline
 30 & 1.7113 & 2.9574 & 7.3930 & 0.4000\\
 10^3 & 2.3905 & 5.3966 & 14.1910 & 0.3803\\
 10^4 & 2.5577 & 6.3381 & 16.9596 & 0.3737\\
 10^5 & 2.6310 & 6.8832 & 18.6069 & 0.3699\\
 10^6 & 2.6613 & 7.1720 & 19.4993 & 0.3678
\end{array}
\]
The columns \(c_{\mathrm{BVV},T},B_T,C_T\) are partial sums of nonnegative series.
The displayed digits describe the finite calculations only. We have
no numerical tail bound for the full constants or their ratio.
With the \emph{same} restriction \(T=30\) on the data at \(10^9\),
the first table's four entries become \(1.7076,7.0189,4.7018,0.4950\).

\paragraph{Two checks on individual conics.} For \((1,1,1)\)
use \(F=(r^2-s^2,2rs,r^2+s^2)\) in~\eqref{eq:density}.
The real area is \(\pi\). At odd primes \(I_p=1-p^{-2}\),
and \(I_2=1\) since the content is two exactly when both parameters
are odd. Thus the factor \(1/8\) gives \(1/\pi\simeq0.318310\).
The observed ratio at \(10^9\) is \(10056/\sqrt{10^9}\simeq0.317999\).

For \((1,1,5)\) the predicted coefficient for \(P\) is
\(1/(3\pi\sqrt5)\simeq0.047451\). The \(l=1\) sum in Section~5.1
predicts only four fifths of this. At \(10^9\) a separate scan of
\(x^2+y^2=cz^2\) for \(c=125,5\) gives \(1198\) from \(l=1\)
and \(1502\) from~\eqref{eq:inversion}. Direct addition gives
\(1502\), or \(0.047497\) after normalization.

\paragraph{The shortfall in \(Q_{30}\).}
Each least type \((\by,d)\) and squarefree \(e\) contributes
\(b_{\by,d}/\sqrt{h_d(e)}\) to \(C_{30}\), with \(b_{\by,d}\)
as in Appendix~\ref{sec:localnum}. If the first least representative
of the type has height \(H_0\), this contribution to the count
starts only at \(H_0 h_d(e)\). We took the smallest observed height
of each least type and summed the weights for \(H_0h_d(e)\le X\).
Types absent by height \(X\) cannot contribute at any multiplier.
Even at fixed \(T\), new multiplier classes appear at larger heights.
At \(X=10^9\) this sum is \(6.946364\), compared with
\(Q_{30}(X)/\sqrt X\simeq7.018928\) and \(C_{30}\simeq7.392969\).
Taking differences before rounding, the absent classes account for
\(0.4466\), while the classes already present exceed their combined
leading terms by \(0.0726\). The net deficit is \(0.3740\), or \(5.06\%\).
For fixed \(T\), Appendix~\ref{sec:localnum} gives
\(Q_T(X)/\sqrt X=C_T+O_T(X^{-1/6})\). At
\(X=10^6,10^7,10^8,10^9\) the deficits for \(T=30\) multiplied
by \(X^{1/6}\) are \(12.68,12.75,12.01,11.83\), respectively.

\paragraph{The apparent second term.}
The common-square sum samples \(Q\) at all smaller heights.
In~\eqref{eq:second} each decade has the same logarithmic weight.
For a count \(F\) and comparison coefficient \(c\), write
\[
 I_X(F,c)=c\gamma+\frac12\int_1^X
        \left(\frac{F(t)}{\sqrt t}-c\right)\frac{dt}{t}.
\]
Thus \(D=\lim_{X\to\infty} I_X(Q,C)\) by~\eqref{eq:second}.
For the computation, each triple counted by \(F\) at height \(n\le X\)
adds \(n^{-1/2}-X^{-1/2}\) to \(c(\gamma-\tfrac12\log X)\).

\begin{samepage}
At \(X=10^9\) the three interval columns give the signed contributions
to the integral, including the factor \(1/2\). The last column uses \(G=A_{30}\)
and \(G=A\), respectively, to show the residual in the actual counts.
\[
\begin{array}{c|rrr|rr}
 (F,c)&[1,10^3]&[10^3,10^6]&[10^6,10^9]& I_X(F,c)
     &G(X)/\sqrt X-\tfrac c2\log X\\ \hline
 (Q_{30},C_{30}) &-21.34&-8.06&-2.54&-27.68&-27.89\\
 (Q,C_{10^6}) &-63.16&-46.54&-29.33&-127.77&-131.37
\end{array}
\]
\end{samepage}
In the second row the shortfall of \(Q(t)/\sqrt t\) relative to
\(C_{10^6}\) up to \(t=10^6\) alone contributes \(-109.70\),
against \(c\gamma\simeq11.26\). Thus a large negative residual
already arises from smaller heights. Replacing the partial sum
\(C_{10^6}\) by \(C\) changes \(I_X\) by
\((\gamma-\tfrac12\log X)(C-C_{10^6})\le0\).
The integral beyond \(X\) in~\eqref{eq:second} has no numerical
error bound here, so the sign of \(D\) remains open.

\appendix
\section{Uniform counting on a diagonal conic}\label{sec:appendix}
\numberwithin{equation}{section}
\setcounter{equation}{0}

We prove Lemma~\ref{lem:uniform}. The key is to impose divisibility
of the parametrization on whole lattices. On each lattice we can
divide the height form by the modulus \emph{before} reducing it.
This makes the lattice error uniform even for a very large initial
rational point.

\subsection{Parameters and content}
Write \(q(\mathbf z)=d_1z_1^2+d_2z_2^2-d_3z_3^2\),
\(B=\sqrt U\) and \(\Delta=4d_1d_2d_3\). If the conic has no
rational point take \(f_{\mathbf d}=0\). Otherwise complete any
primitive integral zero to the middle column of a unimodular matrix
\(M\). Following the parametrization in \cite[\S\S2--3]{Sofos}, write
\[
 q(M(s,y,t)^{\mathsf T})=G(s,t)+yL(s,t),\qquad
 G=as^2+cst+ft^2,\quad L=bs+et.
\]
Twice the symmetric matrix of the transformed form has determinant
\(-8d_1d_2d_3=-2(ae^2-cbe+fb^2)\). Thus
\[
 \mathbf F(s,t)=M(sL,-G,tL)^{\mathsf T}
 =\underbrace{M\begin{pmatrix}b&e&0\\-a&-c&-f\\0&b&e\end{pmatrix}}_{T}
 (s^2,st,t^2)^{\mathsf T},\qquad |\det T|=\Delta .
\]
This invertible image of the Veronese map parametrizes the entire
conic since \(q(\mathbf F)=0\). In particular \(\mathbf F\) never
vanishes on a nonzero real pair. As \(q=0\) forces the zero vector
when \(z_3=0\), \(F_3\) has constant sign there and \(\Phi=|F_3|\)
is a positive definite integral binary quadratic form.

For a primitive pair the content \(h=\gcd(\mathbf F)\) divides
\(\Delta\), by applying the adjugate of \(T\) and using
\(\gcd(s^2,st,t^2)=1\). The height test is
\(\sqrt{d_3}\Phi\le Bh\). Counting all primitive pairs passing this
test gives \(8F_{\mathbf d}(U)+O(1)\). Each projective parameter
occurs twice, and off the coordinate lines there are four projective
sign choices per positive solution. At most six projective points
lie on those lines.

\subsection{A divisor sum of lattices}
For each possible content \(\lambda\mid\Delta\), impose
\(\sqrt{d_3}\Phi\le B\lambda\) and weight primitive pairs by
\[
 \mathbf 1_{h=\lambda}
  =\sum_{k\lambda\mid\Delta}\mu(k)\mathbf 1_{k\lambda\mid\mathbf F}.
\]
Fix \(n=k\lambda\). On primitive pairs \(n\mid\mathbf F\) is
equivalent to \(n\mid L,G\), by unimodularity. If no primitive
pair satisfies these congruences, skip the term. Otherwise take
one as the second vector of an integral unimodular parameter basis.
In the new coordinates \((s,t)\) the \(t^2\) coefficient of \(G\)
vanishes modulo \(n\), so \(G\equiv sJ(s,t)\pmod n\) for a linear
form \(J\). Use
\[
 \mathbf 1_{n\mid sJ}
 =\sum_{d\mid n}\ \sum_{e\mid n/d}\mu(e)
       \mathbf 1_{de\mid s}\,\mathbf 1_{n/d\mid J}.
\]
Indeed the inner inversion selects \(d=\gcd(s,n)\). Include the
condition \(n\mid L\) and impose primitivity at primes of \(n\)
by the sum of \(\mu(j)\) over \(j\mid\gcd(s,t,n)\).
For example, when \(n=4\) the choices \(d=1,2,4\) correspond
respectively to \(s\) odd, \(s\equiv2\pmod4\) and \(4\mid s\),
requiring \(4\mid J\), \(2\mid J\) and no condition on \(J\).
We obtain at most \(\tau(n)^3\) signed lattice counts, with
primitivity outside \(n\) still to be imposed. Each lattice
\(\Lambda\) contains \(n\Z^2\) and satisfies \(n\mid\mathbf F\)
on \emph{all} its vectors, since its congruences imply \(n\mid L,G\).

\subsection{Reducing the height on each lattice}\label{sec:reduceheight}
In a basis of \(\Lambda\), \(\Phi/n\) is a positive definite integral
form. Integrality of the mixed coefficient follows by evaluating
on the sum of the basis vectors. Choose a shortest nonzero vector
for this form. It is primitive in \(\Lambda\), so complete it to
a basis and shear the second vector by an integral multiple of the
first. Rounding the mixed coefficient modulo twice the leading coefficient gives
\[
 \Phi/n=A u^2+Duv+C v^2,\qquad |D|\le A\le C .
\]
Since \(A\ge1\), this is at least \((u^2+v^2)/2\).
Thus the ellipse \(\mathcal E=\{\sqrt{d_3}\Phi/n\le1\}\) in these
coordinates lies in a fixed disc. For \(r>0\),
\begin{equation}\label{eq:lattice}
 \#\bigl(r\mathcal E\cap(\Z^2\setminus\{0\})\bigr)
   =r^2\operatorname{area}(\mathcal E)+O(1+r).
\end{equation}
Only unit squares meeting the boundary affect the area comparison,
apart from the origin. Splitting at the coordinate extrema gives
four monotone arcs of total variation \(O(r)\), uniformly also
for translated grids.

Assume \(B\ge1\). To impose primitivity outside \(n\) in the
ambient parameter lattice, write the pair as \(m\mathbf w\)
with \((m,n)=1\) and weight by \(\mu(m)\). Membership in
\(\Lambda\) is unchanged on division by \(m\), since all defining
congruences have moduli dividing \(n\). The new height bound is
\(\sqrt{d_3}\Phi(\mathbf w)/n\le B/(km^2)\). The left side is at
least one for a nonzero vector, so we may stop at \(m\le\sqrt B\).
Applying~\eqref{eq:lattice} with \(r=\sqrt{B/k}/m\) gives
\[
 \frac{B}{k}\operatorname{area}(\mathcal E)
   \sum_{\substack{m\ge1\\(m,n)=1}}\frac{\mu(m)}{m^2}
   +O\bigl(\sqrt B\log(2B)\bigr).
\]
The area tail costs \(O(\sqrt B)\) since the areas are bounded.
There are at most \(\tau(\Delta)^2\) pairs \(k,\lambda\).
Summing and dividing by eight gives a constant \(f_{\mathbf d}\)
times \(B\) with error
\(O(\tau(\Delta)^5\sqrt B\log(2B))\). The limit proves
\(f_{\mathbf d}\ge0\), and the area formula gives
\(f_{\mathbf d}\ll\tau(\Delta)^5\). For \(0<U<1\) the count
vanishes and \(\sqrt U\le U^{1/4}\). The divisor bound now gives
the lemma for every \(U>0\).\hfill\(\square\)

\section{Local factors for the numerical comparisons}\label{sec:localnum}

We give the calculation for the second table of
Section~\ref{sec:numbers}. Fix a least type \(\by\), with
\(W=y_1y_2y_3\) squarefree, and a divisor \(d\mid W\).
Let \(b_{\by,d}\) be the coefficient of \(\sqrt X\) for the
least representatives of this type with entry gcd \(d^2\).
Put \(d_i=(d,y_i)\). Writing \(x_i=(d/d_i)v_i\) and dividing
by \(d^2\) gives the conic
\[
  \sum_i c_i v_i^2=0,\qquad
  (c_1,c_2,c_3)=(y_1^3/d_1^2,y_2^3/d_2^2,-y_3^3/d_3^2).
\]
Indeed at \(p\mid d_i\) the original valuations are \(3,2,2\),
with the three at \(i\). Require the reduced entries to be primitive
and \(v_i\) a unit at each \(p\mid d_i\). Conversely, these tests
force the product of the primes of valuation one in the reduced
triple to be exactly \(d\). They recover precisely the least
representatives in question by Lemma~\ref{lem:least}.

Write \(\lambda_p\) for the limit of \(p^{-2n}\) times the number
of solutions modulo \(p^n\) with these tests. Then
\[
 b_{\by,d}=\frac{\pi}{8W^{3/2}}\prod_p\lambda_p .
\]
Here is a measure calculation to specify the normalization.
On the patch \(v_3=1\) use the differential \(dv_1/(2c_2v_2)\)
divided in absolute value by the local height. In homogeneous
coordinates the numerator becomes
\((v_3\,dv_1-v_1\,dv_3)/(2c_2v_2)\), of degree one under scaling.
It represents the same differential up to sign on cyclic charts
by the conic equation. Under parametrization it gives the measure
in Section~4.2 up to a rational scalar common to all places.
Indeed on a unit chart one can use any nonzero partial derivative
to obtain a regular nonvanishing differential there, and the degree
one scaling identifies the resulting trivialization of
\(K_{\mathcal C}(1)\) up to a scalar. The product formula cancels
that scalar.

At a finite prime partition by the first unit coordinate and set
it to one. The local height is then one. Counting lifts in the
two remaining coordinates gives the integral of the absolute
differential on the chart. More explicitly, on a sufficiently
small neighbourhood of a solution, take the quadratic form and
one free coordinate as local coordinates. The inverse Jacobian
is the reciprocal absolute value of the nonzero partial derivative
in the other coordinate. Integrating over form values in
\(p^n\Z_p\) and multiplying by \(p^n\) gives the chart integral
for large \(n\), by compactness and local constancy. Restoring
the unit coordinate gives \(1-p^{-1}\), exactly the factor in
Section~4.2. At infinity the two branches on \(v_3=1\) give
\[
 \frac{1}{\sqrt{|c_3|c_2}}\int_{-\sqrt{|c_3|/c_1}}^{\sqrt{|c_3|/c_1}}
 \frac{du}{\sqrt{|c_3|-c_1u^2}}=\frac{\pi}{\sqrt{|c_1c_2c_3|}} .
\]
The height cutoff is \(\sqrt X/d\) and
\(\sqrt{|c_1c_2c_3|}=W^{3/2}/d\). The factor \(1/8\) is as
in~\eqref{eq:density}. If the conic has no rational point,
a local factor vanishes by the Hasse--Minkowski theorem.

For \(p\nmid 2W\) we have \(\lambda_p=1-p^{-2}\) by counting
the \(p+1\) projective points of a smooth conic over \(\mathbb F_p\)
and lifting its nonzero vectors. For odd \(p\mid y_i\), the two
other coordinates must be units. Reduction modulo \(p\) and
nonsingular lifting give, with \(\{i,j,k\}=\{1,2,3\}\),
\[
 \lambda_p=(1-p^{-1})
 \left(1+\left(\frac{-c_jc_k}{p}\right)\right)
 (1-p^{-1})^{\mathbf1_{p\mid d}} .
\]
The last factor imposes the extra unit condition at \(i\).
The symbol is unchanged by removing the squares \(d_j^2,d_k^2\).
At two, count admissible solutions modulo eight and divide by \(64\).
Primitivity ensures an odd coordinate with odd coefficient.
For \(n\ge3\), changing the first odd coordinate with odd coefficient
by \(2^{n-1}\) pairs solutions modulo \(2^n\) with opposite next bit
of the form. Exactly half lift, each in eight ways, so the normalized
density is stable. For \(d=1\) this calculation recovers
\cite[(2--12)]{BVV}, using \(\prod_{p>2}(1-p^{-2})=8/\pi^2\).

For each \(W\le T\) assign every prime to one of the three positions.
Sum \(b_{\by,1}\) for \(c_{\mathrm{BVV},T}\), and sum all
\(b_{\by,d}\) for \(B_T\). For \(C_T\) weight each \(b_{\by,d}\) by
\[
 \sum_{e\ {\rm squarefree}}h_d(e)^{-1/2}
 =\frac{\zeta(3/2)}{\zeta(3)}
    \prod_{p\mid d}\frac{1+p^{-1/2}}{1+p^{-3/2}} .
\]
Indeed by Lemma~\ref{lem:least} the primes occurring in at least
two new cube factors recover \(e\), and toggling them recovers the
least type. For a fixed new vector the sum over \(d\mid W\) is
finite, so taking its limit and summing the nonnegative coefficients
gives \(C\) as \(T\to\infty\).
\paragraph{Rate at fixed \(T\).} The rate used in Section~\ref{sec:numbers} is
unconditional for each fixed \(T\). The number of least
representatives of type \((\by,d)\) up to \(U\ge1\) is
\[
 b_{\by,d}\sqrt U+O_T(U^{1/4}\log(2U)).
\]
Indeed in Section~4.1 specifying \(d\) adds only residue tests at
primes of \(W\) on the primitive roots. In each of the finitely
many parameter classes the region has scale \(U^{1/4}\).
For a common divisor \(m\ll_T U^{1/4}\) of the parameters,
the translated grid estimate of Section~\ref{sec:reduceheight} after division costs
\(O_T(1+U^{1/4}/m)\). The classes already enforce primitivity
at primes of their modulus. Summing by M\"obius inversion gives
the stated error, including \(O_T(U^{1/4})\) for the tail
of the area series.

For primitive roots, sum this estimate at \(U=X/h\) with
\(h=h_d(e)=fb^3\le X\). Since \(f\mid d\), the number of such
multipliers up to \(V\) is \(O_T(V^{1/3})\). Thus the omitted
main terms cost \(O_T(\sqrt X\sum_{h>X}h^{-1/2})=O_T(X^{1/3})\)
for each type. On \(X/2^{j+1}<h\le X/2^j\), \(j\ge0\), the
errors total \(O_T(X^{1/3}(j+1)2^{-j/12})\).
Summing proves \(Q_T(X)=C_T\sqrt X+O_T(X^{1/3})\).
The restriction on the least representative is unchanged by
common squares, so~\eqref{eq:common} also holds for \(A_T,Q_T\).

The local sums use integer residue tests and extended precision
floating-point sums. No proof depends on these decimal values.

\section*{Formal verification and acknowledgements}
The supplement \texttt{erdos943-lean.zip} uses Lean~4.34.1 and
Mathlib~\cite{Mathlib}. The two imported number-theoretic estimates
are OpenAI's \texttt{jointRadicalBound} and its bound for fixed
powers of the divisor function \cite{OAILean}. The specialization
to \(\Q\), the grid argument and the counting proof give
\texttt{SquareFull.realHeight} and \texttt{SquareFull.radical\_uniform}.
The theorem \texttt{Erdos943.erdos\_943} uses the definitions of
\texttt{Nat.Powerful} and \texttt{sumRep} from \cite{FormalConjectures}.
The replay compiles the target propositions separately from the proofs.
It checks their transitive axioms against \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.

For triples, \texttt{SquareFull.realTail} and \texttt{SquareFull.rootTail}
give the large-cube estimate and \(\mathrm T(1/7,1/14)\).
The formalization includes the finite conic decompositions,
\eqref{eq:common} and the inequalities for the gcd.
The transfer to \(P,Q\) and the leading term for \(A\) take the
truncated asymptotics as inputs. The conic estimates and densities,
the second term, the joint limit law and the separate argument with
four factors are proved here on paper.

ChatGPT and Codex (OpenAI) assisted with the mathematical arguments,
literature checks, writing, review, computation and Lean formalization.

\end{document}